\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=15pt,headsep=7mm,footskip=13mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{link}{HTML}{18516A}
\usepackage[pdfencoding=auto,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Stability and cost spectra of minimal substitution conflicts},pdfauthor={Luca Pezzullo},pdfkeywords={extremal stability, signed clauses, cost spectra, Fibonacci numbers, Lucas numbers},pdfsubject={Stability and cost spectra of minimal conflicts}}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.8em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\K}{\mathrm{K}_3}
\newcommand{\LP}{\mathrm{LP}}

\newcommand{\Pos}{\mathcal P}
\newcommand{\Neg}{\mathcal N}

\newcommand{\op}[1]{\overline{#1}}
\newcommand{\I}{\mathrm{I}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\cost}{K(\Gamma)}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\MI}{M_{\I}}
\newcommand{\MII}{M_{\II}}
\newcommand{\gap}{g_*}
\newcommand{\loss}{\mathcal E}
\newcommand{\de}{\delta}
\newcommand{\Spec}{\mathcal S}
\newcommand{\rootv}{\star}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\LARGE\bfseries Stability and cost spectra of minimal\\[2pt] substitution conflicts\par}
\vspace{11pt}
{\large Luca Pezzullo\par}
\vspace{3pt}
University of Padova, Italy\\
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[3pt]
December 22, 2026
\end{center}
\vspace{3pt}
{\small\noindent\textit{Preface on the use of AI.} This work was developed with extensive use of OpenAI ChatGPT. The models contributed to the stability arguments and spectrum constructions, the development and internal checking of the proofs, and the drafting, translation and revision of the manuscript. They also helped design, implement and run programs for finite checks.\par}
\medskip
\begin{quotation}\small
\noindent\textbf{Abstract.} We study the attainable costs of minimal conflicts in two classes of signed substitution profiles. At every width we find the second distinct maximum and give a criterion for all families attaining it. A numerical certificate characterizes membership in the entire spectrum and yields witnesses with at most $2b+1$ functions on $b$ indices. We determine both spectra at binary and unrestricted width. In the unrestricted case we obtain a sharp threshold for stability of the component order, a quantitative bound for the cost of missing clauses, and the exact first overlap between local losses within the stable range. The overlap occurs in that range from $b=11$ in the acyclic class and from $b=17$ in the cyclic class.
\end{quotation}
{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 05C35. Secondary 11B39, 05C20.\par
\par}

\section{Three different gaps}

Consider a set of signed requirements on local monotone Boolean functions, linked by comparisons of their inputs. If the requirements are minimally inconsistent, how close can their cost come to its maximum without attaining it? A loss can be forced by the order of the dependency components. It can also occur within an optimal order when a required clause is unavailable. Even in the latter situation, the sum of the individual losses can exceed the actual loss, since two missing edges may destroy the same derivation path.

We separate these effects. Theorem~\ref{second} gives the second value at arbitrary width. Theorem~\ref{certificate} replaces the search over function families by a certificate with at most one rule per used block. Theorems~\ref{structural}, \ref{quant} and \ref{threshold} determine three aspects of stability at unrestricted width. The certificate is needed because realizing a weight-zero clause can force another clause of positive weight.

The profile comes from the substitution problem in \cite{logic}. The extremal values and the families attaining them are studied in \cite{bounds}. Sections~\ref{base} and~\ref{maxima} derive the common tree and order facts here to make the stability arguments independent of those manuscripts. The signed graph is related to minimally infeasible partial assignments in aggregation \cite{dokow,agg}. The word representation used below is a restricted nested canalizing form \cite{he}. The cost concerns a minimal set of requests with all comparisons retained, a different minimality convention from deletion of arbitrary structural constraints in obstruction theory \cite{larose}.

\section{Requests, trees and orders}\label{base}

Let $\Gamma$ be a nonempty family of nonconstant monotone Boolean functions on $b$ indices. Dummy indices are allowed. A finite poset of rows carries labels $g_v\in\Gamma$ increasing pointwise in its order. For each index $i$ there is a preorder $R_i$ extending the row order. Assign bits $a_i(v)$ increasing for $R_i$. A request at $v$ prescribes $g_v(a(v))=1$ for sign $+$, zero for $-$. Requests are compatible if no positive is below a negative. A minimal conflict is a compatible infeasible set made feasible by deleting any one request.

For $g$, let $\Pos(g)$ list the minimal sets of inputs forced to zero that suffice to force output zero, and $\Neg(g)$ the analogous sets for one. The positive request imposes positive disjunctions on $\Pos(g)$, the negative request disjunctions of negated bits on $\Neg(g)$, by minimization of a violating certificate. All clauses have size at most $k$, with $k\ge2$. Every essential index occurs in both lists, by considering adjacent arguments witnessing essentiality.

On the $2b$ signed types, with bar denoting opposition, draw $\op x\to y$ and $\op y\to x$ for each pair of distinct literals in one clause. A pair is recurrent if $[\op x]=[y]$ in the component notation for strong connectivity. Put $e(g,s)=0$ if \emph{any} clause of sign $s$ supplied by $g$ contains a recurrent pair, and $e(g,s)=1$ otherwise. Call a recurrent binary a transfer and every other clause ordinary. Define $\cost$ to be the largest total request weight in a minimal conflict over all profiles for $\Gamma$.

In class I the graph is acyclic. In class II it has a directed cycle, every clause containing a recurrent pair is binary, and no $g\le h$ in $\Gamma$ have $e(g,+)=e(h,-)=0$, even if $g=h$. Thus all zero-weight signs are jointly compatible. For fixed $b,k$ and class write $M$ for the largest $\cost$, $\de=M-\cost$ for a family's deficit and $\Spec$ for the set of attainable costs.

\paragraph{Logical interpretation.}
In $\K$ use $0,u,1$ with $u=1/2$, minimum, maximum, $1-x$ and constants $0,1$. Only one is designated. Interderivable terms have identical one sets. In information order $u$ lies below the incomparable Boolean values. For fixed one set $T$, zeros can form any disjoint upset $Z$ containing all remaining total points. Indeed let $m_v$ conjoin the determined literals of $v$, $D_A=\bigvee_{v\in A}m_v$ and $M_Y=\bigvee_{x\in Y}(x\wedge\neg x)$. With the usual empty meets and joins, $(D_T\vee M_Y)\wedge\neg D_Z$ realizes those regions, since opposite points have no common refinement. Hence choices between the least and greatest information endpoints are upset bits on projected valuations. On rows where the endpoints of a context differ, the indicator of its more informative output is monotone in those bits and persists under refinement. Any monotone assignment on the selected projections extends by upward closure.

All discrete-order witnesses below have this interpretation. Give each index a private block encoding each row's predecessors in $R_i$ by ones for membership and $u$ otherwise. Give rows distinct total external markers and include $p=0,d=u$ in all projections. With reference $p$ the choices are $u,0$. With $X$ all atoms, use
\[
 M_X\vee\bigvee_v\left(m_v\wedge
   \left(\bigvee_{x:v(x)=u}(x\vee\neg x)\ \vee\ g_v(\neg z_1,\ldots,\neg z_b)\right)\right)
\]
where $z_i$ are the substitution slots and the $g_v$ use positive connectives. The chosen row reads the bits on $\{u,1\}$. A proper refinement saturates its guard. Other partial assignments are masked by $M_X$, and totals determine $d$. In $\LP$, designating $u,1$, negate references, replacements and output and negate each slot inside the context. Thus both observations, exact and designated, realize the same witnesses.

\enlargethispage{1.35\baselineskip}
\begin{lemma}\label{costform}
Take a symmetric topological order of components
\[
 A_1,\ldots,A_r,\ Z_1,\ldots,Z_c,\ \op A_r,\ldots,\op A_1
\]
with self-opposite centres $Z_i$. For every component $A$ put
\[
 D(A)=\max_{\substack{C\ {\rm ordinary\ from}\ (g,s)\\ x\in C,\ [x]=A}}
 \left(e(g,s)+\sum_{y\in C\setminus\{x\}}D([\op y])\right)
\]
with empty maximum $-\infty$. Then $\cost=\max_A(D(A)+D(\op A))\ge2$.
\end{lemma}
\begin{proof}
Opposition reverses the condensation. Remove a non-self-opposite source and its opposite sink repeatedly, since a self-opposite source is isolated. The $A_i$ are early blocks and their opposites late. An early block uses one type per index, and is a singleton or has both signs. A centre needs at least three indices since on two every step reverses both sign and index. In an ordinary clause each dependency is strict. At most one literal is early or central, since two would give a backwards edge, an edge between isolated centres or a recurrent pair.

Expand a unit-propagation contradiction in two proof trees for opposite literals. Permanent implications preserve type and transfers preserve component for free. Other inferences use the displayed recurrence. Every indispensable request occurs. If propagation stops consistently, set all free late literals true. This satisfies residual ordinary clauses, each with at least two free literals, and all noncentral transfers and comparisons. Any remaining failure uses intact central comparisons and transfers alone, hence has cost zero by minimality.

For the converse, unfold two finite maximizing choices on opposite components independently. Transport heads within a component using directed paths of transfers, because internal arcs cannot come from long clauses. Join opposite heads. This produces a tree in which every incidence of a clause is paired to its opposite. Take a distinct row for each clause with its full supplying request and a discrete global order. Compare bits on every edge from positive to negative in that index. The comparisons are matchings per index. Each edge can favour at most one end, so $n-1$ edges cannot satisfy $n$ clauses. After deletion of a request, have every other node select the edge towards it. Give both ends equal bits favouring the selecting node, and set off-clause bits favourably. One favourable literal then suffices for the whole request by minimality of the support. Thus this conflict is minimal.

For finiteness on used indices, induct in topological order. Every essential type occurs. At a cyclic component take an internal transfer arc $\op x\to y$. The function supplying it has weight one in the opposite sign, by the condition with itself, and an ordinary clause containing $\op x$. Hence a cyclic component has value at least one, and a used singleton component has nonnegative value. In II opposite cyclic components give at least two, also when identical. In I both signs of any essential index have value at least one.
\end{proof}

After suppressing transfers, each link of the tree joins opposite components. For $n$ ordinary nodes and $c'$ central links the number of early or central incidences is $n-1+c'\le n$. Either there is one all-late root, or cutting the unique central link gives two central roots. Other vertices have early heads and children strictly earlier than themselves. A \emph{rule} is the choice of a supplying function, sign and clause with its head, or an all-late clause at the root. Children correspond to the opposites of the remaining literals, all literals for an all-late root. One may use the same maximizing rule at every occurrence of each block, since copies unfold independently. A central closure can use the best central head twice.

\paragraph{Capacities of an order.}
Put $q=k-1$. Keep decreasing lists $X,Y$ of early positive and negative entries, initially empty, padded with zeros. Write $S_h$ for the first $h$ entries' sum and set
\[
 P=1+S_q(Y),\qquad N=1+S_q(X),\qquad U=\max(P,N).
\]
Insert $P$ in $X$ at a positive singleton, $N$ in $Y$ at a negative one. A mixed block with multiplicities $(p,n)$ simultaneously inserts $p$ copies of $U$ in $X$ and $n$ in $Y$. Write $W_i$ for the value inserted at block $i$. The sharp capacity of the order is
\begin{equation}\label{capacity}
 V=\begin{cases}1+\max\{S_k(X),S_k(Y)\}&\text{without centre},\\
 2(1+\max\{S_q(X),S_q(Y)\})&\text{otherwise}.\end{cases}
\end{equation}
Indeed a head has at most $q$ children of opposite sign and a root has $k$. A centre dominates the other closure since $S_k\le2S_q$. Supply each chosen positive clause by a disjunction, each negative by a conjunction. Their opposite signs give only units. Add both binary operations across opposite sides of mixed blocks and on all pairs in centres. These produce exactly the desired components, as a triangle connects opposite types. All other arcs are strict in the order and no binary disjunction implies a binary conjunction on two distinct inputs. The prescribed rules are paid, proving sharpness.

\section{Optimal diagrams}\label{maxima}

Define $a_i=0$ for $i\le0$, $a_i=1+\sum_{h=1}^q a_{i-2h+1}$ for $i\ge1$. Let $d_i=a_{i+1}-a_i$, so $d_i=0$ at negative indices, $d_0=1$, and $d_i=\sum_{h=1}^q d_{i-2h+1}$ for $i\ge1$. Use $F_0=0,F_1=1,F_{i+2}=F_{i+1}+F_i$ and $L_i=F_{i-1}+F_{i+1}$ for $i\ge1$.

\begin{lemma}\label{max}
For $b\ge4$ the maxima are $\MI=a_b+a_{b-1}$ and $\MII=a_b+a_{b-2}$. An optimal order has alternating singletons and in II one double $(1,1)$ after $j$ singletons, where
\[
 j\in\begin{cases}
 \{b-3,b-2\}& k=2,\\
 \{1,b-3\}&k\ge3,\ b\le2k,\\
 \{b-3\}&k\ge3,\ b>2k .
 \end{cases}
\]
The sign of a singleton closing the early sequence without centres is normalized to continue the alternation, ignoring the double.
\end{lemma}
\begin{proof}
Insertion is monotone in the partial sums through $k$ since the new $h$-sum is $\max\{S_h(X),v+S_{h-1}(X)\}$ on inserting $v$. A surplus index in a mixed block can be split off as a following singleton, gaining at least one. A redundant double can be split into opposite singletons starting with the better choice, gaining at least one on the second. A centre can be replaced by a terminal double on fewer indices with capacity at least $2U$. For the maximum it suffices to keep one double in II. Once strict growth in $b$ is proved, equality will also require this form. A strictly improved entry used in a maximizing tree would raise its value, and an unused such entry could instead be discarded while retaining a cycle.

Align the interlaced ideal lists so $X_1\ge Y_1\ge X_2\ge Y_2\ge\cdots$. At a singleton insert $w=1+S_q(X)$ in $Y$ and realign to $((w,Y),X)$. Every insertion is at least the previous largest on its own side by monotonicity of the opposite list and simultaneous insertion in mixed blocks. Compared with inserting $1+S_q(Y)$ in $X$, the advantage in the updated $h$-sum is
\begin{equation}\label{adv}
                     \sum_{a=h}^q(X_a-Y_a)\ge0\qquad(1\le h\le k).
\end{equation}
The unchanged side is also dominant. A double inserts $w$ in both lists and preserves alignment. Interlacing persists, proving optimality of alternation at fixed double position. For a terminal singleton the result is $2+S_q(X)+S_q(Y)$ with either sign, since the updated side wins. Its two types are adjacent in the symmetric order with no direct edge.

With no double the entries are $a_i$ and the root reads $1+\sum_{h=0}^q a_{b-2h}=a_b+a_{b-1}$. A double gives $a_{j+1}$ twice, the second time on the formerly dominant side. Alternating parity then resumes, so the loss $d_{j+1}$ at position $j+2$ propagates at distance $v$ with multiplier $d_v$. With $t=b-j-2$ the total loss from I is
\[
 d_{j+1}E_t,\qquad E_t=\sum_{h=0}^q d_{t-2h}=d_{t+1}+d_{t-2q}.
\]
For $n,t\ge1$ we will use
\begin{equation}\label{prod}
             d_n d_{t+1}\ge d_{n+t-1}.
\end{equation}
For $q=1$ all nonnegative terms are one. For $q\ge2$, $d_i=d_{i-1}+d_{i-2}-d_{i-2q-1}$ for $i\ge3$ by subtraction. Thus $d_i=F_i$ for $1\le i\le2q$ and $d_i>d_{i-1}$ for $i\ge3$ by the odd steps. For $t=1$ equality holds. For $t\ge2$ use monotonicity at $n=1$, and for $2\le n\le2q$ use
\[
 d_{n+t-1}\le F_{n-1}d_{t+1}+F_{n-2}d_t\le F_n d_{t+1}.
\]
For $n>2q$ expand both sides by the odd steps in $n$ and induct. Hence for $q,t\ge2$ equality holds only at $n=2$. The minimum loss is $d_{b-2}$ at $t=1$. At $t=0$ it is $d_{b-1}$, and for $t\ge2$ equality requires $q\ge2,j=1,t<2q$. This proves the claimed values and positions, and strict growth, including the direct values $2,4$ in II at $b=2,3$.

To check rigidity of signs for $q\ge2$, align the updated list with the first ideal one at each singleton. Before a final singleton both sums of order $q$ must be exact. Working backwards, suppose sums of orders $q$ on the first list and $r\in\{q-1,q\}$ on the other must be exact. A wrong side leaves $Y$ instead of $X$ as bound for the unchanged side, impossible when $X_1>Y_1$. A correct step requires exact preceding sums of orders $q,q-1$. With a single suffix letter the double requires both preceding sums of order $q-1$ and the larger of order $q$ exact. With a longer suffix $j=1$ and the ideal lists after the double are $(2,1),(2,0)$. A wrong next side is excluded by the unchanged sum for $r\ge2$ and by \eqref{adv} for $r=1,q=2$. For $q=1$ the maximum of a singleton prefix is the length of its longest alternating subsequence. In I both maxima $b-1,b-2$ before the last step are needed. In II a prefix maximum $m$ gives $2+2m$ for a terminal double and $4+2m$ if one singleton follows. Thus the prefix must alternate.
\end{proof}

\section{A certificate for every attainable cost}

We first describe the restrictions on ordinary rules of weight zero. In a word of distinct signed indices, read from the right with the last variable unmodified, use meet for $+$ and join for $-$. A letter of sign $s$ gives a clause of sign $s$ on itself and all earlier letters of sign $-s$. There is one extra clause of sign opposite to the last on all indices of the last sign. This follows by prepending a meet, which adds a positive unit and extends all negative clauses, or dually a join.

\begin{lemma}\label{free}
Every function is represented by a word in early block order with possible central letters at the end. If a mixed block contributes both signs, it contributes a single letter $p$ of one sign $-s$ followed by one or more letters of sign $s$. All preceding retained letters have sign $s$. The recurrent sign is $s$ and no second block contributes both signs.
\end{lemma}
\begin{proof}
Delete dummy indices. In the first used block, if only one sign is retained, each of its letters gives a unit of that sign. Any other member of the clause would require an earlier used block or an opposite side of the same block. Factor out those units, as meets for positive units or joins for negative ones. Stripping them introduces no new pair and leaves every other essential variable essential.

If both signs occur, at least one sign has no recurrent pair in the original function, by comparison with itself. Say it is positive. Each positive index of this block therefore gives a positive unit in the residual function and belongs to every minimal true support. Each negative index $v$ of the block occurs in a minimal true support. This support has to be $\{p,v\}$ with just one positive index $p$, since every such pair is recurrent and cannot be extended. The residual function is consequently $x_p\wedge(\bigvee_v x_v\vee f)$, omitting $f$ if there is no tail. Indeed other minimal true supports contain $p$ and avoid those $v$. The opposite case is dual. A preceding letter of sign different from the recurrent sign would extend the pair on reinsertion. This also precludes a second use of both signs in another block.

In the central remainder no pair can join distinct centres. If two centres remained, take a minimal true support containing an essential index of the first and a minimal zero certificate containing one of the second. They would be disjoint, which is impossible since their two partial assignments could hold simultaneously. In the one remaining centre a sign without recurrence gives units only. The opposite sign gives their single joint support, of size at most two. This too is a word. An earlier two-sign block precludes a central pair by the same reinsertion argument.
\end{proof}

In particular, ordinary zero-weight clauses before a mixed transfer are early units. An ordinary nonunit of its sign beyond the transfer contains $p$ and has no other child in that block. With a central transfer alone the only ordinary zero-weight clauses are earlier units.

\paragraph{Certificate data.}
For a proposed integer $K\ge2$ choose a sequence of signed singletons and mixed blocks with positive multiplicities on both sides. One may reserve three indices for a centre. Use at most $b$ indices in all. Class I permits only singletons without a centre. Class II requires a mixed block or a centre. Entire early blocks may be unused, with conventional value one and no parent.

For each used early block choose a head of a sign $s$ present there and up to $q$ distinct indices of sign $-s$ in earlier used blocks as children. A child's value $w_h$ is its block's value, counted once per selected index. The head has value
\[
                      w=e+\sum_h w_h,\qquad e\in\{0,1\},\qquad 1\le w<K .
\]
Without a centre close by an all-late root of arbitrary sign with one to $k$ opposite early children and value $K$. With a centre close by a head of either sign with at most $q$ opposite early children and value $w=K/2$. Apply the same sum rule to the closure.

For $e=0$ require one child $p$ in a mixed block $H$ of value $v$. All other children are strictly after $H$ and have $w_h\ge1+v$. In addition require
\begin{equation}\label{extra}
\begin{array}{ll}
 1+v+w\le K & \text{at an early head},\\
 1+v\le w & \text{at a central head},\\
 \text{at least two children} & \text{at an all-late root}.
\end{array}
\end{equation}

\begin{theorem}\label{certificate}
The integer $K$ belongs to $\Spec$ exactly when such a certificate exists. One can realize it with at most $2b+1$ functions of essential arity at most $k+1$, or at most $k$ if all selected rules are paid. All widths remain at most $k$. With $b$ in unary the membership problem belongs to $\mathsf{NP}$.
\end{theorem}
\begin{proof}
Take a maximizing uniform tree of Lemma~\ref{costform}, duplicating one best central choice if appropriate. In a nonunit zero-weight ordinary rule of sign $s$ take the pivot $p$ of Lemma~\ref{free} and the next letter $p'$ of sign $s$. Every other child is a later letter of sign $-s$. Its clause of that sign is paid, since the supplier has recurrence only in sign $s$. It contains $p'$ and makes the child's value at least $1+v$. A zero-weight all-late root must be the extra final clause. It ends the word on sign $-s$ after $p'$, requiring another child. Hence the positive early values reached are strictly below $K$, since the initial paid step, central halving or two positive root children give strictness and values never increase down the tree.

For an early head $x$ of sign $s$, the next letter of sign $-s$ gives a paid clause containing $p'$ and $x$. If there is no such letter the extra final clause does so. In either case it can serve as an all-late root or as a head whose value is at least $1+v+w$. In the latter case the opposite component has nonnegative value by Lemma~\ref{costform}, giving the first inequality in \eqref{extra}. At a central head there is no further letter, and the extra clause is a competing central choice, so $w\ge1+v$. These arguments apply also when additional prefix units were stripped, since the two specified letters persist in the relevant clauses.

Drop zero-valued children, which can only be singletons. They never occur among the just described children of an unpaid nonunit. A zero-weight unit has value zero and disappears with its block. A paid all-late root cannot lose every child since $K\ge2$. Discard unreached blocks, reserving an unused double on two released indices if the only cycle was lost. A winning centre needs just three indices since no two of its types occur in an ordinary rule. This gives the certificate.

Conversely, inside each mixed block take a spanning tree of the complete bipartite graph between signs and add both binary operations on each edge. They connect the block and its opposite separately. In a centre take both operations on a triangle, joining opposite types as well. Other clauses of these functions are units. Supply a paid positive rule by a disjunction, a paid negative one by a conjunction. Its other clauses are units, bounded at early or central heads by their values, and at late roots by $1+w_h\le K$.

For an unpaid rule choose $p'$ of sign $s$ in $H$. In block order write the other children as $y_1,\ldots,y_t$. Add the word
\[
             p^{-s},\ (p')^s,\ y_1^{-s},\ldots,y_t^{-s},\ x^s ,
\]
where exponents are signs and the head $x$ is omitted at an all-late root, in which case $t\ge1$. Its sign $s$ supplies the transfer $\{p,p'\}$ and the desired clause, both free. The opposite sign supplies the unit on $p$, the clauses $\{p',y_i\}$ and, when there is a head, $\{p',x\}$. Their values are bounded precisely by $v\ge1$, the child inequalities and \eqref{extra}. In particular the last clause is an all-late root of value $1+v+w$ for an early head and a central choice of value $1+v$ for a central head.

All nontransfer pairs respect strict component order. To exclude forbidden comparisons, assign one to negative early indices and zero to positive ones. Every positive recurrent word outside a centre starts with a true join and every negative one with a false meet. This includes the mixed transfer operations. For comparisons involving a central operation, choose the centre inputs freely to separate that pair of functions. Between central operations a binary join never implies a binary meet on distinct indices. The family has exactly the required class. Induction from earlier blocks bounds every actual rule by the certificate values, and the chosen rules attain them. If a centre is present, all-late roots from the supplementary clauses also satisfy the stated bounds.

With $r$ early blocks and $c=0$ or $1$ centres, at most $r+1$ selected functions and $2(b-3c-r)+6c$ transfer operations suffice. The special word adds just one variable and all its supplementary clauses have size at most two. Verification uses polynomially many indices and sums of integers checked against $K$.
\end{proof}

\begin{example}
Take $x\wedge p$, $p\vee(p'\wedge z)$, $p\wedge p'$ and the projection $z$. In the order $+x,\{-p,+p'\},+z$ the double has value two. The free positive clause $\{p,z\}$ gives $z$ value two. Stopping at the negative unit on $z$ would suggest three. The same supplier forces the paid negative $\{p',z\}$, giving the actual cost $1+2+2=5$.
\end{example}

\section{The second maximum at every width}

\begin{theorem}\label{second}
For $b\ge4$ the second distinct cost is $M-\gap$, where
\[
 g_{\I}=\begin{cases}
 1&b<2k,\\
 d_{b-2k}+d_{b-2k+1}&b\ge2k,
 \end{cases}
 \qquad
 g_{\II}=d_{\max(0,b-2k-1)} .
\]
Both values have witnesses of essential arity at most $k$. The test in Proposition~\ref{test} characterizes every family attaining them.
\end{theorem}

Write $B_m=a_m-a_{m-2}=d_{m-1}+d_{m-2}$. For $q\ge2$, $B_m\le d_{m+1}$ for $m\ge0$ by the odd steps. We separate $\de=(M-V)+(V-\cost)$.

\subsection{Loss forced by the order}

For $q=1$ the only lower bound beyond integrality is two in I when $b\ge4$. An internal repeated sign leaves the two prefix maxima before the last step at most $b-2,b-3$, since a repeated sign does not increase the maximum. This gives the bound.

Suppose $q\ge2$. In I we need only consider $b\ge2k$. Take the last internal repetition at position $i$, $2\le i\le b-1$. By dominance make the preceding prefix alternating, retaining the orientation of its last letter. Put $t=b-i$. Denote the partial-sum deficits after $u$ subsequent alternating steps on the aligned lists by $X_h^{(u)},Y_h^{(u)}$, now denoting numbers rather than lists. Formula~\eqref{adv} gives
\begin{align*}
 X_h^{(0)}&=\sum_{a=h}^q d_{i-2a},&Y_h^{(0)}&=\sum_{a=1}^h d_{i-2a},\\
 X_h^{(u+1)}&=X_q^{(u)}+Y_{h-1}^{(u)},&Y_h^{(u+1)}&=X_h^{(u)}
 \qquad(1\le h\le k).
\end{align*}
Order-zero deficits vanish. For $u\ge1$, $X_q^{(u)}\ge d_{i-2}d_{u-1}$, since the first step contributes at least $d_{i-2}$ and expanding the recurrence yields the earlier terms at all positive allowed odd distances up to $2q-1$, with nonnegative remainder. The final loss $X_k^{(t)}$ has the same lower bound at $u=t$, directly for $t=1$ and otherwise from $X_k^{(t)}=X_q^{(t-1)}+X_q^{(t-2)}$ and $d_{t-2}+d_{t-3}\ge d_{t-1}$ for $t\ge2$.

For $q\ge3$ this gives $d_{b-5}\ge B_{b-2q}$ by \eqref{prod}, with $i=2$ or $t=1$ immediate. For $q=2$ the initial values of $X_3^{(t)}-B_{i+t-4}$ from the displayed recurrence are
\[
\begin{array}{c|rrrr}
 i\backslash t&1&2&3&4\\\hline
 2&1&1&2&2\\3&1&0&1&2\\4&2&1&4&6\\5&2&2&6&8
\end{array}
\]
Each column satisfies the recurrence with steps one and three from $i=6$, since only $d_{i-2},d_{i-4}$ enter the initial arrays. Each row satisfies it from $t=5$, since $X_2^{(t)}=X_2^{(t-1)}+X_2^{(t-3)}$ from $t=3$. The $B$ terms satisfy the same recurrences there. Extending columns and then rows proves the bound.

In II it suffices to treat $b>2k$. For a single double put $n=j+1$, $t=b-j-2$. Its best possible deficit is
\begin{equation}\label{penalty}
     P(n,t)=d_n d_{t+1}-d_{n+t-1}+d_n d_{t-2q}.
\end{equation}
For $t\ne1$ this is at least $d_{n+t-2q-2}=g_{\II}$. At $t=0$ use $d_{b-1}-d_{b-2}\ge d_{b-4}$. At $t\ge2$ and $n=1$ use $d_{t+1}-d_t\ge d_{t-2}$. At $n=2$ equality holds. For $3\le n\le2q$ the proof of \eqref{prod} gives at least $F_{n-2}(d_{t+1}-d_t)\ge d_{t-2}$ from the first two terms. For $n>2q$ expand by the odd steps in $n$. All smaller $n$ are at least two, and the induction extends to negative right indices by nonnegativity. A zero index on the right occurs at $n+t=2q+2$, already covered by $n\le2q$ for $t\ge2$.

If there are several mixed blocks, retain a double at a position other than $b-3$ and split the rest as in Lemma~\ref{max}. This also works for one larger mixed block except for a terminal triple. For an optimized prefix of $j=b-3$ letters put $A=S_{q-1}(X)$, $B=S_{q-1}(Y)$. A triple gives at most $1+2U+\max(A,B)$ compared with $2+2U+A+B$ for a double and singleton. The difference is at least $1+a_{j-1}$. A centre gives at most $2a_{b-2}$ by splitting all earlier mixed blocks, so loses at least $B_b$. Both bounds suffice.

At $j=b-3$ consider a last prefix repetition at $i$, and put $t'=j-i$. Improve the preceding prefix as above. If $t'=0$ the unchanged partial sum of order $q-1$ loses at least $d_{i-2}$. Otherwise the loss in $U$ is at least $d_j$ if the winning side switches, by the ideal gap between the two $q$-sums. If it does not switch, the total loss is at least $2X_q^{(t')}\ge2d_{i-2}d_{t'-1}$. For $i\ge3,t'\ge2$ this is at least $2d_{j-5}\ge d_{j-2q}$ by \eqref{prod} and $d_{m+1}\le2d_m$ for $m\ge0$. At $i=2$ or $t'=1$ use $2d_{j-3}$ directly. This proves the order bounds.

\subsection{Loss within an optimal order}

In the ideal diagram each singleton takes the last $q$ opposite-sign early indices of preceding blocks, or all if fewer. The double uses the head $p$ continuing the singleton alternation, with the same child rule, and its other type is $p'$. The all-late root takes the last $k$ indices of the final singleton's sign, or of $p'$'s sign at a terminal double, again up to availability. These choices are unique in sign and support for $b\ge4$ because each side's entries strictly increase, the double has a nonempty prefix and the final winning side is strict. Every block is visited, since successive blocks are linked. Write $W_\rootv=M$ for the root and $\lambda_i$ for the number of paths from it to vertex $i$, with $\lambda_\rootv=1$.

For an available rule $a$ at vertex $i$, write $U(a)$ for its children with multiplicity by index. Put
\[
             \ell_i(a)=W_i-e(a)-\sum_{h\in U(a)}W_h .
\]
This is nonnegative. For uniform choices let $\nu_i$ count actual paths reaching $i$. The tree value $K'$ satisfies
\begin{equation}\label{tel}
                 M-K'=\sum_i\nu_i\ell_i .
\end{equation}
Indeed every child weight cancels against its occurrence at the parent. At the highest positive loss, numbering the root last, $\nu_i=\lambda_i$ because all higher choices are ideal. We show that any positive loss there satisfies $\lambda_i\ell_i\ge\gap$. It suffices to do so when $\gap>1$.

\paragraph{Class I.}
Assume $b\ge2k$. Here $W_i=a_i$ and $\lambda_i=E_{b-i}$, since steps between heads have lengths $1,3,\ldots,2q-1$, counted at distance $v$ by $d_v$, and the root starts at offsets $0,2,\ldots,2q$ from $b$. On the same side the cheapest change replaces the smallest selected child by the best excluded one, omitting it if necessary. At the root this costs $B_{b-2q}$, and a side switch costs $B_b$. At $i\ge2q$ it costs $B_{i-2q+1}$, and earlier any positive loss is at least one.

For $q\ge2$ write $u=i-2q$, $v=b-i$. If $u\le0$, then $E_v\ge d_{v+1}\ge B_v\ge B_{b-2q}$. For $u\ge1$ we need
\[
                 d_{v+1}(d_u+d_{u-1})\ge B_{u+v}.
\]
For $u\ge2,v\ge1$ add \eqref{prod} at $n=u,u-1$. At $v=0$ use monotonicity and at $u=1$ use $2d_{v+1}\ge d_v+d_{v-1}$. For $q=1$ the first $b-2$ heads have multiplicity two, and each of the last two loses at least two on a change.

\paragraph{Class II.}
For a nontrivial gap we have $q\ge2$, $b>2k$ and $j=b-3$. The prefix followed by $p$ has the weights of I on $j+1$ indices. At a prefix head $i$ there are at least $2d_{j+1-i}\ge E_{j+1-i}$ paths via the double, since $E_v=d_v+d_{v-1}$ for $v\ge2$ and $E_1=1$. The preceding calculation for length $j+1$ gives a loss at least $B_{j+1-2q}\ge d_{j-2q}$. An unpaid first unit loses one per copy. At all other prefix heads and at $p$ the ideal support includes an earlier opposite prefix sign, so Lemma~\ref{free} rules out an unpaid copy. Changing the double head loses $d_j$ even on one occurrence. To change the children of $p$ the preceding singleton estimate applies directly since the last singleton in I has multiplicity one.

Put $s=s(p)$. The final singleton $z$ takes $p'$ and the last $q-1$ prefix letters of sign $-s$. The root takes $p,z$ and the last $q-1$ prefix letters of sign $s$. These prefix letters exclude an unpaid copy in each case by Lemma~\ref{free}. The oldest selected prefix positions are $j-2q+4$ and $j-2q+3$, giving minimum losses $B_{j-2q+4}$ and $B_{j-2q+3}$. A root side switch gives at most $2U$ where $U=a_{j+1}$, by summing the double entry and at most $q$ earlier entries. All these losses are at least $d_{j-2q}=g_{\II}$.

\subsection{Witnesses and recognition}

\begin{proof}[Completion of the proof of Theorem~\ref{second}]
Use one disjunction or conjunction per prescribed clause and both transfers at the double. In I with $b\ge2k$ replace the root's oldest child $m=b-2q$ by $m-2$, deleting it when $m=2$. This costs $B_m$. For $b<2k$ delete child one at the root for odd $b$, at the last head for even $b$.

In II with $b<2k$ put $j=b-3$ and delete child one at the final singleton for even $b$, at the root for odd $b$. At $b=2k$ put $j=1$. The last head takes $p'$ of weight two and the $q-1$ even suffix letters. Replace $p'$ by the initial singleton of weight one. These edits are at vertices of multiplicity one. The deleted full rule cannot reappear, since it is nonunit and the other operations add only opposite units apart from their own prescribed clauses. Hence equality with $M$ is impossible in this still valid order. The trees constructed give at least $M-\gap$, so the lower bounds on positive deficits give equality. Finally for $b>2k$ in II use the best diagram at $j=1$. Equation~\eqref{penalty} gives exactly $d_{b-2k-1}$. Every supplying operation has arity at most $k$.
\end{proof}

\begin{proposition}\label{test}
Fix any normalized symmetric order of a family. Give its vertices their order capacities, including $W_\rootv=V$ in the absence of centres. Mark a vertex if an available rule has zero local loss with all children already marked, starting with the leaves. The family has second cost precisely in one of the following situations.
\begin{enumerate}
\item $V=M-\gap$ and the root is marked.
\item $V=M$, the root is unmarked, and a single available alternative at some $i$ satisfies $\lambda_i\ell_i=\gap$, with exact rules available at every other vertex reached after that change.
\end{enumerate}
This is a polynomial test on the two explicit clause lists of each function.
\end{proposition}
\begin{proof}
A centre loses at least $B_b>\gap$ for $b\ge4$, so neither case needs a central root. At capacity $M-\gap$ marking is equivalent to attainment by induction. At capacity $M$ use \eqref{tel}. The highest deviation consumes the entire allowed deficit, so every remaining reached rule must be exact. Conversely the stated choices give a tree of the required cost and the missing mark excludes a better value. No intermediate order capacity is possible by sharpness of \eqref{capacity}. Scanning actual rules, recomputing reachability after each candidate change, suffices. Capacities and path counts have polynomial bit length since a diagram has $O(b)$ levels and branching at most $b$.
\end{proof}

\section{Two complete spectra}

\begin{theorem}\label{spectra}
Write $[a,c]_{\mathbb Z}$ for an integer interval. For $b\ge2$ in I and $b\ge3$ in II, if $b<2k$ then
\[
 \Spec_{\I}=[2,F_{b+2}]_{\mathbb Z},\qquad \Spec_{\II}=[2,L_b]_{\mathbb Z}.
\]
For $k=2$,
\[
 \Spec_{\I}=[2,b+1]_{\mathbb Z}\ \cup\ \{2m-1:2\le m\le b\},\qquad
 \Spec_{\II}=[2,2b-2]_{\mathbb Z}.
\]
At $b=2$ class II has only cost two.
\end{theorem}
\begin{proof}
At $b=2$ use a projection and a binary join for the two costs in I, and both binary operations in II. At $b=3$ in I a chain of three heads with a unit root gives four and the alternating optimum gives five. In II an isolated double gives two, a mixed block with multiplicities $(1,2)$ and a root using the two like signs gives three, and a double and singleton give four.

For $b\ge4$ with $b<2k$ the ideal choices in I and in II at $j=b-3$ fit the width. The maxima reduce to the displayed Fibonacci and Lucas numbers. Retain the root edge to the last singleton $z$. Allow arbitrary deletion of its other edges and of the edges from $z$, keeping all earlier heads fixed. Both parents have multiplicity one, and their deleted paths are disjoint since no path from another root child can pass through $z$. The available weights are
\[
 \begin{array}{ll}
 \I & F_2,\ldots,F_b,\\
 \II & F_2,\ldots,F_{b-2},\ F_{b-1},F_{b-1}.
 \end{array}
\]
They sum to $M-2$, begin with one and each is at most one plus the preceding sum. Their subset sums therefore fill $[0,M-2]_{\mathbb Z}$ by induction. For a desired cost choose the smallest index budget that permits it by the maximum, padding with dummy indices. It then exceeds every weight before $z$, since these do not exceed the previous maximum. The retained root edge keeps $z$ strictly below the target. The all-paid certificate of Theorem~\ref{certificate} realizes the exact cost.

For $k=2$ in I every branch is a chain. A unit root gives at most $b+1$. If two branches give more, their combined lengths exceed $b$ and they meet. Uniform choices coincide below the meeting. Above it the lengths have equal parity because they start on the same side and signs alternate. Thus the cost including the root is odd. Single chains give $2$ through $b+1$, and maxima on $m\le b$ indices give all displayed odds. In II the maxima $2m-2$ and their predecessors, with the small cases just checked, fill the interval.
\end{proof}

For general widths the certificate gives an exact search for deficits up to a prescribed $D$. Enumerate block sequences, dropping those of capacity below $M-D$. Visit vertices in decreasing order, beginning with one root or two central copies. Try a rule at each reached vertex and add its current multiplicity to every chosen child, once per index. Prune when $M-V+\sum\nu_i\ell_i$ over processed vertices exceeds $D$. Here each central head uses its individual ideal value $V/2$. This partial sum is nondecreasing by \eqref{tel} with $V$ replacing $M$. Recompute actual values in increasing order and check \eqref{extra} and the remaining certificate restrictions at the end. This takes at most $2^{O(b^2)}$ choices, or $b^{O(kb)}$ for fixed width, without listing families.

\section{Sharp order stability without a width restriction}

For the rest of the paper take $k=b$ and $b\ge4$. An order is optimal if $V=M$. A compatible order is a symmetric component order of the given family. In particular this is a property of the dependencies, without any requirement that the optimal clauses be present.

\paragraph{The classical acyclic order gap.}
For context on extremal counts of paths in acyclic graphs see Golumbic and Perl \cite{gol}. Here the unrestricted order problem in I has a precise antecedent in Stern's array. Start row zero at $(1,1)$ and insert the sum between each pair of neighbours at every step. Before sorting, the two side sums increased by one are exactly the adjacent pairs in row $b$, since either endpoint may be replaced by the sum. Capacity takes the larger endpoint. For $b\ge4$ the two largest distinct row entries $F_{b+2}$ and $F_{b+2}-F_{b-3}$ are both larger than the preceding maximum $F_{b+1}$. Each is therefore a new entry with older neighbours and occurs as a capacity. Thus the class I numerical order gap below is also a consequence of Lansing's Theorems 2 and 4 \cite{lansing}. See Paulin \cite{paulin} for the related continuant approach. The gap for actual families in Theorem~\ref{second} is one at unrestricted width, since a clause can be missing within a maximal order.

\begin{theorem}\label{structural}
The smallest deficit $M-V$ of a nonoptimal order equals
\[
             G_{\I}=F_{b-3},\qquad G_{\II}=F_{\max(1,b-6)} .
\]
When $\de<G$ every compatible normalized order is optimal and the family can be extended to an extremal one within its class. At $\de=G$ some families admit no such extension.
\end{theorem}
\begin{proof}
Sort the two side sums, each increased by one, as $u\ge v$. Without centres the output is $u$. The better singleton, the other singleton and the double act respectively by
\[
    T(u,v)=(u+v,u),\qquad Q(u,v)=(u+v,v),\qquad R(u,v)=(2u,u+v).
\]
These maps are monotone and $T$ dominates $Q$. We start at $(1,1)$, with $T^i(1,1)=(F_{i+2},F_{i+1})$. After $t$ further $T$ steps an initial difference $(x,y)$ changes the first coordinate by $F_{t+1}x+F_ty$. We use
\[
 F_aF_c-F_{a+c-2}=F_{a-2}F_{c-2}\quad(a,c\ge2),
\]
from the addition formula, and $F_aF_c\ge F_{a+c-2}$ also when one index is one and the other is positive.

In I keep a single internal $Q$ at position $i$, improving the other choices to $T$. The loss is $F_{i-1}F_{b-i}\ge F_{b-3}$, with equality at $i=3$. In II with one double and $a=j+1,c=t+1,a+c=b$, \eqref{penalty} reduces to $F_aF_c-F_{b-2}$. With one index equal to one this is $F_{b-3}$. Otherwise it is $F_{a-2}F_{c-2}$. For $b\ge8$ the smallest positive value is $F_{b-6}$ at $a=4$. For $b=4,5$ use $j=0$ and for $b=6,7$ use $j=2$ to obtain one.

An internal wrong singleton at an optimal double position already loses at least one, sufficient through $b=8$. For $b\ge9$ keep just one such step. At $j=1$ the state after the double is $(4,3)$. Before suffix step $\ell$ its two coordinates differ by at least $F_\ell$, by the Fibonacci recurrence starting with gaps one and three. The loss is at least $F_\ell F_{t-\ell}\ge F_{b-5}$. At $j=b-3$ an error at prefix position $i\ge2$ costs $F_{i-1}$ in the second coordinate. After $j-i$ better steps the final double and singleton output $3u+v$, so the multiplier is at least $F_{j-i+1}$, also when $i=j$. The product is at least $F_{b-5}$.

Centres give at most $2F_{b-1}$, losing $L_b-2F_{b-1}=F_b$. For a large mixed block, split off surplus letters down to a triple and split all other mixed blocks. After an optimized prefix of $j$ letters a triple gives at most $(3u,2u)$ coordinatewise, while a double and singleton give $(3u+v,2u)$. The gain at the output is at least $F_{j+1}F_{b-j-2}\ge F_{b-3}$. With several doubles reduce to two and optimize singleton choices. Replacing the second double by $T^2$ gains $(v,0)$. If $i$ indices precede it then $v\ge F_i$, since the first double dominates one $T$. The gain is at least $F_iF_{b-i-1}\ge F_{b-3}$. This covers all orders.

If $\de<G$ the order bound forces optimality. Add the separate missing paid operations of \eqref{capacity}. Their edges respect the strict order, so no existing weight changes and no new recurrent comparison arises.

For sharpness take the attaining nonoptimal orders above and add all compatible binary operations. Between distinct blocks the allowed pair sign is opposite to the earlier index's early sign. On the double add both operations. These additions preserve the order and cost. In I with the third step wrong, the first index alone has all incident pairs of one sign. After removing it the next two indices both have this property. An alternating order on at least three remaining indices permits only one. In II the double is forced by its two signs. Another index precedes it exactly when its two pair signs to the double agree. Thus its nonoptimal position is forced. Any extension attaining the maximum would have to respect these pair signs in an optimal order, which is impossible.
\end{proof}

\section{Local losses and the first overlap}

In an optimal compatible order put $r=b$ in I and $r=b-1$ in II. The ideal children $S_i$ of a head or root are all earlier indices of the prescribed opposite sign, interpreted as blocks. No block is counted twice at a vertex. Write
\[
 W_i=1+\sum_{h\in S_i}W_h,\qquad
 \lambda_\rootv=1,\qquad \lambda_h=\sum_{i:\,h\in S_i}\lambda_i .
\]
At vertex $i$ consider the ordinary rules of its prescribed head, or of the prescribed root sign. These have child sets contained in $S_i$. Put
\[
 c_i=\min_a\left(1-e(a)+\sum_{h\in S_i\setminus U(a)}W_h\right),
 \qquad \loss=\sum_i\lambda_i c_i ,
\]
using $c_i=W_i$ when no such rule exists. The independent minima depend only on available clauses and their supplying signs. They need not minimize the actual loss of an unfolding.

\begin{theorem}\label{quant}
Put $B=F_r$. For an optimal compatible order, $\loss<B$ implies $\de\le\loss$. If $\de<G$, every normalized compatible order satisfies
\[
              \de\le\loss\le\de+\frac{\de^2}{2(B-\de)}.
\]
Thus $\de=o(M)$ is equivalent to eventual existence of an optimal compatible order with $\loss=o(M)$, and then $\loss/\de\to1$ along positive deficits.
\end{theorem}
\begin{proof}
An ideal path starts at the root and may end at any visited vertex, including the root. There are $M$ paths, of which $\lambda_iW_i$ visit $i$. For $1\le i\le r$,
\[
 W_i\ge F_{i+1},\qquad \lambda_i\ge F_{r-i+1},\qquad
 \lambda_iW_i\ge F_r .
\]
Indeed the new weight is the preceding first coordinate and $R$ dominates $T$. A unit increase of the inserted weight contributes $(1,0)$ at a singleton or $(1,1)$ at a double, following the ideal orientation without reoptimizing. Subsequent maps $T,R$ preserve the order of the two differences and $R$ dominates $T$ on them. The resulting first coordinate counts paths to the vertex. The product inequality follows as in Theorem~\ref{structural}.

When $\loss<B$, every minimum has a candidate. Unfold these choices. A path is lost if it takes an omitted edge or ends at an unpaid vertex. The local sum counts each lost path at least once, giving $\de\le\loss$.

For $\de<G$ an optimal uniform choice uses the prescribed root sign, since the final ideal gap between the sides is at least $F_r$ by the final $T$ step. A switch of head at the double loses $F_j$ on both coordinates immediately after it, hence $F_jF_{t+2}\ge F_{b-2}\ge G$ at the output, even allowing every other choice its best capacities. If the double is unreachable one can insert the ideal choice there in the upper bound. We may therefore compare the actual tree directly with subsets of the ideal child sets, assigning empty rules with zero weight to unreachable vertices.

Write $D_i=\nu_i\ell_i$ for the contributions of this policy. Charging a lost path to its first omitted edge or, failing that, its unpaid termination gives
\[
 \de=\sum_iD_i,\qquad
       (\lambda_i-\nu_i)W_i\le\sum_{a>i}D_a .
\]
In the second inequality the missing prefixes to $i$ could have been followed by any of its $W_i$ endings. Hence $\nu_iW_i\ge B-\de>0$ at every vertex. Since $c_i\le\ell_i$,
\[
 \loss-\de\le\sum_i(\lambda_i-\nu_i)\ell_i
 \le\frac{\sum_iD_i\sum_{a>i}D_a}{B-\de}
 \le\frac{\de^2}{2(B-\de)} .
\]
The lower bound follows from the first assertion if $\loss<B$ and from $\de<G\le B$ otherwise. Both $G$ and $B$ are bounded below by positive constant multiples of $M$ by the fixed shifts in the Fibonacci formulas. This proves the asymptotic statements.
\end{proof}

\begin{theorem}\label{threshold}
Define
\[
 T_{\I}=\min_{\substack{2\le h\le b\\ h\ {\rm even}}}
       (F_{h+1}+F_{b-h+1}-1),\qquad
 T_{\II}=\min_{2\le h\le b-1}(L_h+F_{b-h}-1).
\]
If $\de<\min(G,T)$, then $\loss=\de$ in every normalized compatible order. Conversely, for an optimal compatible order, $\loss<\min(G,T)$ implies $\de=\loss$. Whenever $T<G$ there is a family with $\de=T$ and $\loss=T+1$ for the indicated optimal order. This occurs exactly for $b\ge11$ in I and $b\ge17$ in II.
\end{theorem}
\begin{proof}
Suppose $\de<G$ and $\loss>\de$. By \eqref{tel} some head $h$ has positive actual local loss $\ell_h$ and $\nu_h<\lambda_h$. Count all endings after missing prefixes to $h$, and separately the losses directly at $h$ on surviving prefixes. For $0<m_h\le\ell_h\le W_h$ this gives
\begin{equation}\label{overlap}
 \de\ge(\lambda_h-\nu_h)W_h+\nu_h m_h
       \ge W_h+(\lambda_h-1)m_h.
\end{equation}
The first vertex cannot lose locally, since that would lose all its $\lambda_1W_1\ge B$ paths.

In I we have $W_h=F_{h+1}$ and $\lambda_h=F_{b-h+1}$. Every rule is paid. Take $m_h=1$ at even heads and $2$ at odd heads after the first, the least available ideal child weights. The bound at an odd $h$ is at least that at $h-1$, because $W_h-W_{h-1}\ge1$ and $\lambda_{h-1}\le2\lambda_h$. This leaves the stated even minimum.

In II with $j=1$ the double is vertex two. For $h\ge3$ one has $W_h=L_h$, $\lambda_h=F_{b-h}$. The first two multiplicities are $F_b,F_{b-1}$, so a loss at either in \eqref{overlap} would already cost at least $G$. For the rest take $m_h=1$. At $j=b-3$, for the prefix $1\le h\le b-3$ the values are $W_h=F_{h+1}$ and $\lambda_h=L_{b-h-1}$. By Lemma~\ref{free}, the only possible unpaid prefix rules are units. Losing an entire odd head after the first costs at least two locally, so the same even reduction works, using $L_{a+1}\le2L_a$ for $a\ge2$. With $u=b-h-1$ its bound is $L_u+F_{b-u}-1\ge T_{\II}$. At and after the double $W_h\ge F_{b-1}\ge G$, ruling out a missing prefix.

For clarity, the weight formulas follow by summing earlier opposite-side entries or applying $T,R$. For multiplicities in an alternating stretch, two heads two places apart have the same later parents except for the intervening head, giving the backwards Fibonacci recurrence. For $j=1$ the last two suffix multiplicities are $1,1$ when both exist. The double receives one path from the root and the paths to every later singleton, totaling $F_{b-1}$. The first singleton receives these and the paths from the appropriate opposite side, totaling $F_{b-1}+F_{b-2}$. For $j=b-3$ the last two prefix multiplicities read backwards are $3,4$ when present, by inspecting the last singleton, double and root. This also covers a prefix of one. These computations prove the lower threshold. The converse follows from Theorem~\ref{quant} and $G\le B$.

\paragraph{Sharpness.}
Let $T<G$ and choose a minimizing $h$, using the $j=1$ order in II with first sign positive. There $h\ge3$ since the candidate at two exceeds $G$. In either class $W_h<G$, so $h$ precedes the final singleton $z$ and $\lambda_h>1$ by the weight and multiplicity formulas. Exactly one of $z$ and the root takes $h$ as a child. Delete that edge, losing $W_h$ paths. Both possible parents have multiplicity one, and the root retains $z$.

In I delete the first child of weight one from the even head $h$. In II do the same for odd $h$. For even $h$ in II the head is positive, uses the negative member of the double and omits the first singleton. Supply its ideal clause at weight zero by the special word in the proof of Theorem~\ref{certificate}, starting with the negative and then the positive member of the double. All other chosen clauses use separate paid operations and in II both transfers are included. The two edits lose $W_h+\lambda_h-1=T$ paths, since one copy has already disappeared. Hence $\de\le T$.

The independent local minima give $\loss=W_h+\lambda_h=T+1$. Indeed the elementary operations add only opposite units, and the original paid clause at $h$ does not recur. Any supplementary clauses from the special word use only indices through $h$, so they cannot improve a rule headed by $z$. At the root a clause omitting $z$ loses at least $W_z>W_h$, and a unit on $z$ cannot improve the constructed rule. All other minima vanish. If $\de<T$, the proved equality would give $\loss=\de$, a contradiction.

Finally, evaluating the displayed minima by the defining recurrences gives the following differences $G-T$ in order of increasing $b$.
{\small\[
\begin{array}{c|l}
 \I,\ b=4,\ldots,14 & -2,-3,-4,-4,-4,-4,-4,1,9,22,43\\
 \II,\ b=4,\ldots,20 & -2,-3,-4,-5,-7,-9,-11,-13,-15,-17,-17,-15,-7,9,43,103,213
\end{array}
\]}
To extend each positive run by four, try $h+2$ at $b+4$. The recurrences give $T(b+4)+1\le3(T(b)+1)$ and $G(b+4)\ge5G(b)$ in these ranges. Thus the four consecutive strict inequalities propagate indefinitely.
\end{proof}

\begin{example}
In I take $b=12$ and $h=6$. The weight and multiplicity are both $13$. Omit child six at the root and child one at head six. The separate losses total $26$, while the actual loss is $25$ and the cost is $377-25=352$. The unique path charged twice goes directly from the root to six and then to one, where it ends.
\end{example}

\section{Further questions}

The numerical certificate leaves open the complexity of spectrum membership when the index budget is in unary. For intermediate widths the binary parity argument no longer applies and the two final lists need not contain enough small entries for the interval construction. A second question is to determine the first overlap at fixed finite width, where a missing child can be replaced by an earlier one outside the optimal list.

\end{document}